\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{mathpazo,microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,graphicx,placeins}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz,tcolorbox,needspace}

\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Fair Lotteries and the Core in Participatory Budgeting},pdfauthor={Nisarg Shah}}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\definecolor{ink}{HTML}{192F42}
\definecolor{rulegray}{HTML}{A7B7BE}
\definecolor{muted}{HTML}{425969}
\definecolor{Yes}{HTML}{115738}
\definecolor{YesFill}{HTML}{DCF1E4}
\definecolor{No}{HTML}{8F2834}
\definecolor{NoFill}{HTML}{FBE4E4}
\definecolor{Open}{HTML}{855206}
\definecolor{OpenFill}{HTML}{FFF0C8}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{example}{Example}
\newcounter{open}
\newenvironment{open}{\refstepcounter{open}\begin{tcolorbox}[colback=MidnightBlue!3,colframe=MidnightBlue!65,boxrule=.5pt,arc=1pt,left=6pt,right=6pt,top=5pt,bottom=5pt]\textbf{Open Question \theopen.}}{\end{tcolorbox}}

\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\hdr}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}
\setlist{nosep,leftmargin=1.6em,topsep=4pt,itemsep=3pt}
\allowdisplaybreaks[1]
\title{\textbf{Fair Lotteries and the Core in Participatory Budgeting}}
\author{Nisarg Shah\\University of Toronto}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A lottery can give a group its fair share in expectation yet leave its members unrepresented in some realizations. We study which ex-ante and ex-post guarantees can hold together in participatory budgeting (PB), where projects have arbitrary costs and voters have nonnegative additive utilities. Our main result is a lottery that satisfies group resource proportionality (GRP) ex ante and the additament core$^+$ ex post, and gives every unanimous group at least half of its strong unanimous fair share (Strong UFS), the utility that the group could buy fractionally with its share of the budget. For approval utilities, the same lottery achieves full Strong UFS ex ante and the core$^+$ ex post. A second lottery combines GRP with full justified representation (FJR), and for approval utilities we can add fractional extended justified representation ex ante. These lotteries spend the budget in expectation, and every realization is budget balanced up to one project (BB1). If only the expected cost is constrained, we obtain full Strong UFS, GRP and the additament core$^+$ for all additive utilities. A separate lottery combines the fractional core, GRP and fractional Pareto optimality ex ante with fractional Pareto optimality and BB1 ex post. Whether full Strong UFS and the additament core$^+$ are compatible under BB1 for all additive utilities remains open.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}
In participatory budgeting (PB), a group with a tenth of the votes might reasonably ask for a tenth of the budget to be spent on projects its members value. It might also ask that no realized decision leave the group wishing it could take its share and fund its own proposal. When the decision is made by a lottery, these requests concern different objects. The first depends only on the probabilities with which projects are selected. The second must hold for each set of projects that the lottery can select.

Even the first request has two interpretations. A dollar spent on a project that a voter barely values counts in full toward her share of resources, whereas a guarantee stated in utility units can distinguish that project from her favorite. We study both measures. \emph{Group resource proportionality} (GRP) guarantees each group the expenditure that it could achieve if each member spent only her own share of the budget on projects she values. \emph{Strong unanimous fair share} (Strong UFS) guarantees each group of like-minded voters the utility that it could buy fractionally with its share.

For the second request, we use the \emph{additament core$^+$} of \citet{CRSS26}. An objecting group must improve the outcome for its members even when each is credited with her favorite unselected project. This allowance addresses indivisibilities, and the plus sign indicates that voters may participate fractionally and propose fractional quantities. A different tradition asks for justified representation, which compares a group's demands with the utility of its best represented member. The strongest such notion we consider is \emph{full justified representation} (FJR). The choice between the two affects which ex-ante guarantees are attainable.

\begin{table}[t]
\centering
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[x=1cm,y=1cm,inner sep=0pt,outer sep=0pt,
  every node/.style={text=ink,font=\normalsize},
  group/.style={font=\bfseries,align=center},
  sub/.style={font=\normalsize,align=center,text=muted},
  row/.style={anchor=west,font=\bfseries,align=left},
  note/.style={anchor=west,font=\small,align=left,text=muted}]
\newcommand{\cellstatus}[4]{%
  \fill[#3Fill] (#1-1.985,#2-.305) rectangle (#1+1.985,#2+.305);
  \node[font=\bfseries,text=#3] at (#1,#2) {#4};}
\draw[line width=.8pt,ink] (0,1.48)--(16.30,1.48);
\node[group,anchor=west,align=left] at (.10,.78) {Ex-ante\\guarantee};
\node[group] at (10.235,1.12) {Ex-post guarantee};
\draw[rulegray,line width=.45pt] (4.17,.81)--(16.30,.81);
\node[group] at (6.17,.425) {Additament core$^+$};
\node[group] at (10.235,.425) {FJR/EJR/JR};
\node[group] at (14.30,.425) {Fractional PO};
\draw[ink,line width=.55pt] (0,.055)--(16.30,.055);
\foreach \y/\lab in {-.33/GRP,-1.01/Strong UFS,-1.69/Fractional core,-2.37/Fractional PO}
  \node[row] at (.10,\y) {\lab};
\foreach \x in {6.17,10.235,14.30}{\cellstatus{\x}{-.33}{Yes}{Yes}}
\cellstatus{6.17}{-1.01}{Open}{Open}
\cellstatus{10.235}{-1.01}{No}{No}
\foreach \y in {-1.69,-2.37}{
  \cellstatus{6.17}{\y}{No}{No}
  \cellstatus{10.235}{\y}{No}{No}}
\foreach \y in {-1.01,-1.69,-2.37}{\cellstatus{14.30}{\y}{Yes}{Yes}}
\draw[ink,line width=.8pt] (0,-2.76)--(16.30,-2.76);
\node[row] at (.10,-3.19) {Joint guarantees};
\node[sub,anchor=west] at (5.00,-3.19) {Ex ante};
\node[sub,anchor=west] at (11.23,-3.19) {Ex post};
\newcommand{\combo}[4]{%
  \fill[YesFill] (0,#1-.450) rectangle (16.30,#1+.450);
  \node[note,text=Yes,font=\small\bfseries] at (.10,#1) {#2};
  \node[note,text=Yes,font=\small\bfseries] at (5.00,#1) {#3};
  \node[note,text=Yes,font=\small\bfseries] at (11.23,#1) {#4};}
\combo{-4.07}{Stability}{GRP and $1/2$ of Strong UFS}{Additament core$^+$}
\combo{-5.05}{Efficiency}{Fractional core, GRP, Strong UFS\\and fractional PO}{Fractional PO}
\combo{-6.03}{Pareto improvement}{$1/2$ of Strong UFS}{Integral PO and\\core up to one}
\combo{-7.01}{Expected budget only}{Strong UFS and GRP}{Additament core$^+$}
\draw[ink,line width=.8pt] (0,-7.54)--(16.30,-7.54);
\end{tikzpicture}}
\caption{Compatibility for arbitrary nonnegative additive utilities and positive costs. Each cell of the matrix concerns one pair of guarantees. In the FJR/EJR/JR column, the positive result holds even with FJR and the negative results hold even with JR. Each row below the matrix holds jointly for one lottery. All lotteries spend $B$ in expectation. The matrix and the first two joint rows require BB1 and, in committee elections, exactly $k$ winners. The Pareto improvement row guarantees $c(W)<B+\max_a c_a$ and exactly $k$ winners in committee elections. The last row constrains only the expected cost. Ex-post Pareto optimality is measured at the realized cost.}\label{tab:results}
\end{table}

\subsection{Our Results}
\Cref{tab:results} summarizes our results for additive utilities. Project costs may differ, and all our lotteries spend the public budget in expectation. Except where we say otherwise, every realization is \emph{budget balanced up to one project} (BB1), so that adding or removing a single project suffices to reach or cross the budget. In a committee election, where projects have unit costs, these realizations contain exactly the prescribed number of winners.

\paragraph{Fairness and stability.}
Our main result is a lottery with GRP ex ante and the additament core$^+$ ex post that also gives every unanimous group at least half of its Strong UFS benchmark (\Cref{th:main}). A second lottery combines GRP with FJR (\Cref{th:fjr}). For Strong UFS, no such combination with justified representation is possible: it conflicts even with justified representation (JR), the weakest axiom of this kind. We give a simple election that exhibits this conflict and in which Strong UFS is nevertheless compatible with the additament core$^+$ (\Cref{ex:private}).

\paragraph{Approval utilities.}
When voters have approval utilities, the lottery of \Cref{th:main} achieves full Strong UFS, and the additament core$^+$ becomes the core$^+$ (\Cref{th:approval-core}). This holds for arbitrary costs. We also strengthen our second lottery to satisfy fractional extended justified representation (fractional EJR) ex ante (\Cref{th:approval-fjr}).

\paragraph{Full Strong UFS under an expected budget.}
For additive utilities, we achieve full Strong UFS together with GRP and the additament core$^+$ when only the expected cost is constrained (\Cref{th:mean}). Whether this is possible under BB1 is our main open question.

\paragraph{Efficiency.}
A single lottery satisfies the fractional core, GRP and fractional Pareto optimality (fractional PO) ex ante (\Cref{th:efficient}). The fractional core implies Strong UFS, and ex-ante fractional PO implies ex-post fractional PO. In \Cref{app:pareto}, we show how to add integral PO ex post to the utility guarantees of \Cref{th:main} at the expense of other properties.

\subsection{Our Techniques}
\paragraph{Funding a stable set.}
The lottery of \Cref{th:main} fixes a set of projects that appears in every realization. The ordered harmonic entropy rule of \citet{CRSS26} yields a set that resists objections, but bounding its total cost leaves open who pays for it. We give a funding argument with a separate bound on what each group pays, which leaves enough of each group's budget to buy the utility it is still owed. For \Cref{th:fjr}, we instead fix the outcome of the greedy cohesive rule of \citet{PPS21}.

\paragraph{Discounted elections.}
For \Cref{th:mean}, we allow the stable set to vary across realizations. We separate the desired expected utilities and expenditures from the attainable ones. Each separating objective defines a new election with discounted prices, and a stable set in that election certifies the required inequality in the original one.

\paragraph{Augmenting an equilibrium.}
For \Cref{th:efficient}, we start from a capped Lindahl equilibrium, which may leave money unspent. We extend it to a maximum flow while maintaining positive welfare weights that certify efficiency.

\subsection{Related Work}
\paragraph{Best of both worlds.}
The approach of combining guarantees before and after randomization was developed in fair division~\citep{AFSV24} and brought to committee voting by \citet{ALSVW23}. \citet{ALSVW24} introduced lotteries for PB, including the BB1 property. For binary utilities, they combine Strong UFS with FJR, and for cardinal utilities they show that even individual fair share, which guarantees each voter her proportional fraction of the utility that she could buy fractionally with the entire budget, is incompatible with JR. This property is weaker than Strong UFS. \citet{ALSVWCollective} give a unified treatment. \citet{SV24} introduced GRP for approval committees through network flows and showed that it is compatible with FJR, and \citet{ALSVWCollective} extend this to PB when utilities equal costs. We use the same flow approach, and \Cref{th:fjr} covers all additive utilities.

\paragraph{The core.}
\citet{BGP26} proved that approval committee elections admit a committee in the core$^+$. For additive utilities the core can be empty, and \citet{Skowron26} proved the existence of outcomes in the core up to one project. \citet{CRSS26} strengthened this to the additament core$^+$. The closest result to ours is due to \citet{AV26}, who combine GRP with the core$^+$ for approval committees in polynomial time. \Cref{th:main} extends the existence of such a lottery to arbitrary costs and additive utilities, and \Cref{th:approval-core} retains the core$^+$ and Strong UFS for approval utilities with arbitrary costs. With arbitrary costs, Strong UFS no longer follows from GRP.

\paragraph{Efficiency.}
\citet{JLT26} showed that ex-ante weak Pareto optimality, which excludes only improvements that are strict for every voter, is incompatible with ex-post JR for approval committees, and hence so is the fractional core. They also constructed fractional committees satisfying the fractional core, GRP and Pareto optimality. We extend this construction to additive utilities and arbitrary costs using the capped equilibrium of \citet{KP25}. \citet{ABS26} identify structured domains of committee elections in which the fractional core ex ante is compatible with the core ex post.

\section{Model and Guarantees}\label{sec:model}
Let $N$ be a finite set of voters and $C$ a finite set of projects. Project $a$ costs $c_a>0$. Voter $i$ has an entitlement $b_i>0$, and entitlements sum to the public budget $B\le c(C)$. We write $b(S)=\sum_{i\in S}b_i$, $c(W)=\sum_{a\in W}c_a$, and $c(x)=\sum_a c_ax_a$. Equal entitlements $b_i=B/|N|$ correspond to the Hare quota. Our positive results allow unequal entitlements, and our impossibilities hold even for equal ones. In a \emph{committee election}, projects have unit costs and $B=k$ is an integer.

Voter $i$ has nonnegative additive utility $u_i(x)=\sum_a u_{ia}x_a$. We identify a set $W$ with its incidence vector. A lottery over sets $W$ has marginals $x_a=\Pr(a\in W)$, so $u_i(x)=\E u_i(W)$. Write $A_i=\{a:u_{ia}>0\}$ and $A(S)=\bigcup_{i\in S} A_i$. A voter may have zero utility for every project.

\paragraph{Budgets.}
A set $W$ satisfies \emph{BB1} if $c(W)=B$, if $c(W)<B$ and adding some unselected project makes the cost at least $B$, or if $c(W)>B$ and deleting some selected project makes the cost at most $B$. Every lottery we construct has expected cost $c(x)=B$. Whenever we claim BB1, we also guarantee $c(W)<B+\max_a c_a$ in every realization and exactly $k$ winners in committee elections. These guarantees come from the rounding procedure in \Cref{lem:round}.

\subsection{Ex-Ante Guarantees}
For voter $i$ and budget $t\ge0$, define the fractional benchmark
\[
        \beta_i(t)=\max\{u_i(z):z\in[0,1]^C,\ c(z)\le t\}.
\]
A \emph{unanimous group} consists of voters whose utility vectors $(u_{ia})_{a\in C}$ are equal up to positive scaling. A maximal unanimous group is a \emph{type}.

\begin{description}[leftmargin=0pt,labelsep=0pt,labelwidth=0pt,style=nextline]
\item[Group resource proportionality (GRP).]
We use the expenditure form of GRP~\citep{SV24,ALSVWCollective} and extend it to additive utilities through the supports $A_i$. For every $S\subseteq N$ we require
\begin{equation}\label{eq:grp}
       \sum_{a\in A(S)}c_ax_a\ge R_b(S):=
         \min_{T\subseteq S}\{b(S\setminus T)+c(A(T))\}.
\end{equation}
By the max-flow min-cut theorem, $R_b(S)$ is the largest amount that the voters in $S$ can spend if each spends at most her entitlement on projects she values and no project receives more than its cost.
\item[Strong unanimous fair share (Strong UFS).]
For every unanimous group $S$ and $i\in S$ we require $u_i(x)\ge\beta_i(b(S))$~\citep{ALSVW24}. It suffices to check types. For $\gamma\in[0,1]$, \emph{$\gamma$-Strong UFS} requires $u_i(x)\ge\gamma\beta_i(b(S))$ instead.
\item[Fractional core.]
No nonempty $S$ can choose $z\in[0,1]^C$ with $c(z)\le b(S)$ and $u_i(z)>u_i(x)$ for every $i\in S$. A unanimous group below its benchmark can block with a purchase attaining the benchmark, so the fractional core implies Strong UFS.
\end{description}

\paragraph{Fractional Pareto optimality (fractional PO).}
A vector $x\in[0,1]^C$ is \emph{fractionally Pareto optimal} at its cost if no vector in $[0,1]^C$ of cost at most $c(x)$ gives every voter weakly higher utility and some voter strictly higher utility. Ex ante, this applies to the marginals. Ex post, it applies to every realized set at its own cost. The ex-ante property implies the ex-post one, since replacing a single positive-probability realization by a fractional improvement would improve the marginals.

\subsection{Ex-Post Guarantees}
Entitlements stay fixed regardless of the realized expenditure. The guarantees below do not require $c(W)\le B$, and we state budget guarantees separately.

\paragraph{Additament core$^+$.}
Write $h_i(W)=\max_{a\notin W}u_{ia}$, with $h_i(C)=0$. Following \citet{CRSS26}, let $y_i\ge0$ be participation levels, not all zero, and let $z_a\ge0$ be quantities with $c(z)\le\sum_i b_i y_i$. Voter $i$ evaluates the proposal at
\[
 D_i^W(y,z)=\sum_{a\in W}u_{ia}\min\{z_a,y_i\}
                     +\sum_{a\notin W}u_{ia}z_a .
\]
The proposal \emph{blocks} $W$ if every $i$ with $y_i>0$ satisfies
\begin{equation}\label{eq:block}
 D_i^W(y,z)> y_i u_i(W)
 \qquad\text{and}\qquad
 D_i^W(y,z)\ge y_i\bigl(u_i(W)+h_i(W)\bigr).
\end{equation}
We call $W$ \emph{stable} if no proposal blocks it, that is, if it is in the additament core$^+$. A voter who participates in a block must value some unselected project. Enlarging $W$ weakly decreases $D_i^W(y,z)$ and weakly increases both thresholds, so every superset of a stable set is stable.

\paragraph{Justified representation.}
\emph{Full justified representation} (FJR) requires, for each nonempty $S\subseteq N$ and $T\subseteq C$ with $c(T)\le b(S)$, that
\[
      \max_{i\in S}u_i(W)\ \ge\ \min_{i\in S} u_i(T).
\]
\emph{Extended justified representation} (EJR) replaces the right side by $\sum_{a\in T}\min_{i\in S}u_{ia}$, and \emph{justified representation} (JR) considers only singletons $T$. These are the additive definitions of \citet{PPS21} and \citet{ALSVW24}. Thus FJR implies EJR, which implies JR.

\paragraph{Using types.}
For Strong UFS and stability, we often treat a type as a single voter $i$ whose budget $b_i$ is the total entitlement of its members, and scale its utilities so that $\max_a u_{ia}=1$ unless they are all zero. We then write $\beta_i=\beta_i(b_i)$. This does not affect stability. In a block, we may raise all participation levels in a type to the largest one, which preserves affordability, and the member at that level witnesses \eqref{eq:block} for the type. Conversely, we may give all members of a participating type the same participation level. We split the payments and personal prices of a type among its members in proportion to their entitlements. For FJR we use the original voters and utilities.

\subsection{Two Tools for Completing a Lottery}\label{sec:tools}
\begin{lemma}[Support flow]\label{lem:flow}
Suppose voters have made payments only on projects they value, with no voter exceeding her budget and no project receiving more than its cost. Then there are marginals $x$ with $c(x)=B$ that satisfy GRP and such that, for every project $a$, $c_ax_a$ is at least the total payment already made to $a$.
\end{lemma}
\begin{proof}
Consider the network with an arc of capacity $b_i$ from the source to each voter $i$, an arc of unlimited capacity from each voter to each project she values, and an arc of capacity $c_a$ from each project $a$ to the sink. Complete the given payments to a maximum flow by augmenting paths, which never decrease the flow into the sink from any project. Fix $S\subseteq N$. In the final residual graph, let $T$ consist of the voters of $S$ reachable from the source. All projects in $A(T)$ are reachable, so they are fully funded, and they receive no money from unreachable voters, since a positive payment gives a reverse arc. Voters in $S\setminus T$ are unreachable, so they spend their entire budgets, and they do so outside $A(T)$. Hence the expenditure on $A(S)$ is at least $b(S\setminus T)+c(A(T))$, which gives \eqref{eq:grp}. Divide the project totals by the costs, and increase coordinates arbitrarily until the total cost is $B$. This is possible because $B\le c(C)$.
\end{proof}

\begin{lemma}[Rounding]\label{lem:round}
For any $x\in[0,1]^C$ with $c(x)=B$, there is a lottery with marginals $x$ in which every realization $W$ satisfies BB1 and $c(W)<B+\max_a c_a$, contains every project with $x_a=1$ and contains no project with $x_a=0$. In committee elections, $|W|=k$ in every realization.
\end{lemma}
\begin{proof}
While two coordinates are fractional, vary them in opposite directions at constant cost. Randomize between the endpoints of the feasible segment with probabilities giving the current point as their mean. At least one more coordinate becomes integral. Repeat until at most one coordinate is fractional, and round it, if it exists, by a Bernoulli trial. Adding or deleting that project then witnesses BB1, and any excess over $B$ is strictly below its cost. With unit costs and an integral budget, a single fractional coordinate is impossible.
\end{proof}

\section{A Stable Set That Leaves Money for Fairness}\label{sec:stable}
\begin{theorem}\label{th:main}
Every additive PB instance admits a lottery that satisfies GRP and $1/2$-Strong UFS ex ante, and the additament core$^+$ and BB1 ex post.
\end{theorem}

The construction fixes a stable set $P$ that is contained in every realization. A single system of personal prices certifies the stability of all realizations. To see where the main difficulty lies, suppose we know only that $c(P)\le B$. Even if $P$ can be funded by its supporters, one type could pay its entire budget for a project that gives it almost no utility. We need to compare the charge to each type with what it would cost that type to buy the same utility for itself.

For type $i$ define $V_i=u_i(P)$ and let
\[
 C_i(v)=\min\{c(z):z\in[0,1]^C,\ u_i(z)\ge v\}
\]
for $0\le v\le u_i(C)$. This function is convex and $C_i(0)=0$. We say that type $i$ has \emph{approval utilities} if $u_{ia}\in\{0,1\}$ for every $a$. The following lemma is the key to the construction. The payments $p$ deter deviations, while the larger amounts $f$ pay for the selected projects.

\begin{lemma}[Funding a stable set]\label{lem:fund}
There are a set $P\subseteq C$, rates $\sigma_i>0$ and payments $0\le p_{id}\le f_{id}$ for each type $i$ and $d\in P$ such that, writing $t_i=\sum_{d\in P}p_{id}$ and $f_i(P)=\sum_{d\in P}f_{id}$,
\begin{align}
 p_{id}&\le \sigma_i u_{id},&
 \sum_i \sigma_i u_{ig}&< c_g \quad(g\notin P),\label{eq:offer}\\
 t_i+\sigma_i h_i(P)&=b_i \quad\text{if }h_i(P)>0,&
 \sum_i f_{id}&=c_d\quad(d\in P),\label{eq:budget}\\
 f_{id}&\le 2p_{id},&
 f_i(P)&\le b_i .\label{eq:twice}
\end{align}
Moreover, $f_i(P)\le C_i(V_i)$ for every type $i$ with approval utilities.
\end{lemma}

We prove the lemma in \Cref{app:fund}. We take $P$ from the ordered harmonic entropy rule of \citet{CRSS26} and increase the payments on projects that still need funding. We stop an increase as soon as it reaches its individual bound, even when the type can afford more. If a project remained underfunded, deleting it and inserting suitable replacements would improve the ordered entropy objective. The individual bounds, which are not needed for the existence of a stable set, are what let us use this argument for lotteries.

\begin{proof}[Proof of \Cref{th:main}]
Let $P$, $\sigma$, $p$ and $f$ be as in \Cref{lem:fund}.
\hdr{Stability.}
Define personal prices $\pi_{id}=p_{id}$ for $d\in P$. For $g\notin P$, let $\pi_{ig}$ be slightly larger than $\sigma_i u_{ig}$ when $u_{ig}>0$ and zero otherwise. By \eqref{eq:offer} and \eqref{eq:budget}, we can do this so that $\sum_i\pi_{ia}\le c_a$ for every $a$. If type $i$ participates in a block $(y,z)$ of $P$, it values some project $g\notin P$ with $z_g>0$. By \eqref{eq:block},
\begin{align*}
 \pi_i(z)&>\sum_{d\in P} p_{id}z_d+
 \sigma_i\left(h_i(P)y_i+\sum_{d\in P}u_{id}(y_i-z_d)_+\right)\\
 &\ge \bigl(t_i+\sigma_i h_i(P)\bigr)y_i=b_i y_i .
\end{align*}
Here $\pi_i(z)=\sum_a\pi_{ia}z_a$, and the second inequality uses $p_{id}\le\sigma_iu_{id}$. Summing over participants gives $c(z)>\sum_i b_iy_i$, which contradicts affordability. These prices also work for every superset $W$ of $P$, since a participant meeting the thresholds in \eqref{eq:block} at $W$ also meets them at $P$. Taking $y_i=1$, we see that every $z\in[0,1]^C$ with $\pi_i(z)\le b_i$ satisfies $u_i(z)<u_i(W)+h_i(W)$ whenever $h_i(W)>0$. A purchase attaining $\beta_i$ costs at most $b_i$ and $\pi_{ia}\le c_a$, so
\begin{equation}\label{eq:floor}
             V_i<\beta_i\quad\Longrightarrow\quad \beta_i<V_i+h_i(P).
\end{equation}

\hdr{How much a type has paid.}
The payments satisfy $p_{id}\le\min\{c_d,\sigma_i u_{id}\}$ for $d\in P$, and $\sigma_i u_{ig}\le c_g$ for $g\notin P$. Consequently
\begin{equation}\label{eq:costbound}
 t_i\le\sum_{d\in P}\min\{c_d,\sigma_i u_{id}\}
   =\sigma_i V_i-\sum_{a\in C}(\sigma_i u_{ia}-c_a)_+
   \le C_i(V_i).
\end{equation}
For the last inequality, any $z\in[0,1]^C$ with $u_i(z)\ge V_i$ satisfies $\sigma_iV_i-c(z)\le\sum_a(\sigma_iu_{ia}-c_a)z_a\le\sum_a(\sigma_iu_{ia}-c_a)_+$. Since $f_i(P)\le2t_i$ by \eqref{eq:twice}, the type pays at most $2C_i(V_i)$, twice the cheapest cost of obtaining its utility from $P$.

\hdr{Buying the remaining utility.}
Fix a type, suppress its index and suppose $V<\beta$. From the projects outside $P$, the type can obtain utility $\beta-V$ for at most $b-C(V)$. To see this, order the units of utility by increasing cost per unit, ignoring zero-value projects. Removing the projects of $P$ removes a total of $V$ units. The first $\beta-V$ surviving units cost at most as much as the units between $V$ and $\beta$ in the original order. Their cost is therefore at most $C(\beta)-C(V)\le b-C(V)$.

Write $q=C(V)$ and buy as much of this outside purchase as the remaining budget permits, up to the full purchase. If $V\ge\beta/2$ the type already has the desired guarantee. Otherwise $q\le bV/\beta<b/2$ by convexity. Since $f(P)\le 2q$, the resulting utility is at least
\begin{equation}\label{eq:half}
       V+\frac{b-2q}{b-q}(\beta-V)\ge\beta-V>\beta/2.
\end{equation}
If $f(P)\le C(V)$, the full purchase is affordable and the type reaches $\beta$.

\hdr{Completing all purchases together.}
Take the coordinatewise maximum of $\one_P$ and the vectors that the types buy. Process the types in any order, and charge each type only for the increases that its own purchase causes. Together with $f$, these are payments on valued projects that respect all budgets and costs. Split each type's payments among its members, and apply \Cref{lem:flow} followed by \Cref{lem:round}. The marginals only increase in \Cref{lem:flow}, so every type retains the utility computed above. Every realization contains $P$, so it is stable.
\end{proof}

Some types receive their full benchmark from the same lottery, regardless of the utilities of the other types. We say that type $i$ has \emph{cost-proportional utilities} if $u_{ia}/c_a$ is the same for every $a\in A_i$.

\begin{corollary}\label{cor:types}
In the lottery of \Cref{th:main}, every type with approval or cost-proportional utilities receives its full Strong UFS benchmark.
\end{corollary}
\begin{proof}
For a type $i$ with approval utilities, \Cref{lem:fund} gives $f_i(P)\le C_i(V_i)$, so the type can afford the full purchase in the proof of \Cref{th:main} whenever $V_i<\beta_i$. For a type with cost-proportional utilities, \eqref{eq:grp} gives an expenditure of at least $\min\{b_i,c(A_i)\}$ on $A_i$, which is what a purchase attaining $\beta_i$ spends on $A_i$.
\end{proof}

\section{Representation and Its Limits}\label{sec:representation}
\begin{theorem}\label{th:fjr}
Every additive PB instance admits a lottery that satisfies GRP ex ante, and FJR and BB1 ex post.
\end{theorem}
\begin{proof}
Run the greedy cohesive rule of \citet{PPS21} on the original voters. All voters start active. Among nonempty groups $S$ of active voters and sets $T\subseteq C$ with $c(T)\le b(S)$, maximize $\min_{i\in S}u_i(T)$. Break ties by smaller $c(T)$. If the maximum is positive, include $T$ in the outcome, retire $S$ and repeat. Later groups may again choose projects that are already included. Stop when there are no active voters or the maximum is zero.

Each chosen group can fund $T$ with each member paying only for projects she values. Indeed, for $D\subseteq T$ let $H$ consist of the voters in $S$ who value a project of $D$. If $b(H)<c(D)$, then $c(T\setminus D)<b(S\setminus H)$, so $S\setminus H$ is nonempty and can afford $T\setminus D$. Its members do not value any project in $D$, so they lose no utility, which contradicts the maximality of $\min_{i\in S}u_i(T)$ or the tie-breaking by cost. Since $b(H)\ge c(D)$ for all $D\subseteq T$, the required payments exist by the max-flow min-cut theorem. Charge only for newly added projects. The paying groups are disjoint, so the union is fully funded.

Consider any $S$ and $T$ with $c(T)\le b(S)$ and $\min_{i\in S}u_i(T)>0$. Some member of $S$ must retire, since otherwise $(S,T)$ would remain available at termination. When the first such member retires, $(S,T)$ is still available, so she receives utility at least $\min_{i\in S}u_i(T)$. This proves FJR. Complete the payments by \Cref{lem:flow} and round by \Cref{lem:round}. Every realization contains the funded union, which preserves FJR.
\end{proof}

The proof combines the observation of \citet{ALSVWCollective} that groups can afford their requests in the greedy cohesive rule with the flow of \Cref{lem:flow}. For additive utilities, GRP guarantees a group expenditure on projects that its members value, but their utility for these projects may be small.

\subsection{Impossibilities}\label{sec:impossible}
We now justify the negative entries of \Cref{tab:results}. All of them hold for committee elections with equal entitlements.

\paragraph{Strong UFS and justified representation.}
The following example adapts the construction that \citet{ALSVW24} use to show that individual fair share is incompatible with JR.

\begin{example}[Private favorites]\label{ex:private}
Consider a committee election with $k\ge2$ seats and $n\ge k^2$ voters with equal entitlements. Each voter has utility one for a private project and utility $\varepsilon$ for each of $k$ common projects, where $0<\varepsilon<1/n$. All other utilities are zero. The Strong UFS benchmark of each voter is $k/n$. A committee with $r$ common projects has total utility $k-r+rn\varepsilon$, which is less than $k$ unless $r=0$. Hence Strong UFS requires that all winners be private projects with probability one.

\hdr{JR fails.}
A committee of private projects leaves at least $n-k$ voters with zero utility. Their total entitlement is $k(n-k)/n\ge k-1\ge1$, so they can afford a common project. This violates JR.

\hdr{The additament core$^+$ holds.}
Every set $W$ of $k$ private projects is stable. Indeed, $u_i(W)+h_i(W)\ge1$ for every voter $i$, so each participant in a block needs $D_i^W(y,z)\ge y_i$. The utilities of all voters for any single project sum to at most one, so $\sum_i D_i^W(y,z)\le c(z)\le(k/n)\sum_i y_i<\sum_i y_i$, a contradiction. A uniformly random set of $k$ private projects therefore satisfies GRP and Strong UFS ex ante and the additament core$^+$ ex post.
\end{example}

The example also shows why we use the additament core$^+$ rather than the justified additament core of \citet{CRSS26}, in which a voter is credited only with her favorite unselected project in the proposed deviation. For $q\ge1$, the $q$-justified additament core excludes every nonempty $S\subseteq N$ and $T\subseteq C$ with $c(T)\le b(S)$ such that each $i\in S$ has $u_i(T)>u_i(W)$ and $u_i(T)\ge q(u_i(W)+\max_{a\in T\setminus W}u_{ia})$, where the maximum over the empty set is zero. When $k\ge q+1$, a group of $n-k$ voters with zero utility can propose $k-1$ common projects, which give each member utility $(k-1)\varepsilon\ge q\varepsilon$. Thus Strong UFS is incompatible with the $q$-justified additament core for every finite $q$.

\paragraph{Fractional core and fractional PO.}
\citet{JLT26} exhibit an approval committee election in which every committee satisfying JR is strictly worse for all voters than some fractional committee of the same size. A lottery over committees satisfying JR thus satisfies neither fractional PO nor the fractional core, in the latter case because the grand coalition blocks. For approval utilities, the additament core$^+$ also implies JR, since a group with no approved winner could otherwise propose a commonly approved project that it can afford. This gives the negative entries in both columns.

\paragraph{Hard budgets.}
We cannot replace BB1 by the requirement that $c(W)\le B$ in every realization. Suppose that $B=2$ and two voters have entitlement one each. The first voter values only a project of cost one, and the second values only a project of cost two. Every stable set contains the first project, since otherwise the first voter could block alone. If $c(W)\le2$, the second project is then never selected, although the second voter's Strong UFS benchmark is half of her utility for it. Thus no positive fraction of Strong UFS is compatible with the additament core$^+$ under a hard budget, even if the budget may be left unspent.

\section{Approval Utilities}\label{sec:approvals}
In this section, voters have \emph{approval utilities} $u_i(W)=|A_i\cap W|$. We strengthen the ex-ante guarantees in both \Cref{th:main,th:fjr}. \Cref{tab:approval} summarizes the results.

\begin{table}[t]
\centering
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[x=1cm,y=1cm,inner sep=0pt,outer sep=0pt,
  every node/.style={anchor=west,align=left,text=ink,font=\bfseries},
  entry/.style={text=Yes,font=\small\bfseries}]
\draw[ink,line width=.8pt] (0,1.00)--(16.30,1.00);
\node at (.10,.56) {Domain};
\node at (5.40,.56) {Ex-ante guarantee};
\node at (11.85,.56) {Ex-post guarantee};
\draw[ink,line width=.55pt] (0,.13)--(16.30,.13);
\fill[YesFill] (0,.045) rectangle (16.30,-.79);
\fill[YesFill] (0,-.87) rectangle (16.30,-1.705);
\fill[YesFill] (0,-1.785) rectangle (16.30,-2.62);
\node[entry] at (.10,-.37) {Approval PB};
\node[entry] at (5.40,-.37) {GRP and Strong UFS};
\node[entry] at (11.85,-.37) {Core$^+$ and BB1};
\node[entry] at (.10,-1.29) {Approval committees};
\node[entry] at (5.40,-1.29) {GRP, Strong UFS and GFS};
\node[entry] at (11.85,-1.29) {Core$^+$};
\node[entry] at (.10,-2.20) {Approval PB};
\node[entry] at (5.40,-2.20) {GRP and fractional EJR};
\node[entry] at (11.85,-2.20) {FJR and BB1};
\draw[ink,line width=.8pt] (0,-2.70)--(16.30,-2.70);
\end{tikzpicture}}
\caption{Results for approval utilities. Each row gives simultaneous guarantees for one lottery with expected cost $B$. In committee elections, every realization has exactly $k$ winners.}\label{tab:approval}
\end{table}

\subsection{Fair Shares and the Core}
For approval utilities, $u_i(W)+h_i(W)=u_i(W)+1$ whenever voter $i$ approves an unselected project. The additament core$^+$ is then the \emph{core$^+$} of \citet{BGP26}, extended to arbitrary costs. It implies the core, which excludes every nonempty $S\subseteq N$ and $T\subseteq C$ with $c(T)\le b(S)$ and $u_i(T)>u_i(W)$ for all $i\in S$, and the core implies FJR.

\begin{theorem}\label{th:approval-core}
Every approval PB instance admits a lottery that satisfies GRP and Strong UFS ex ante, and the core$^+$ and BB1 ex post.
\end{theorem}
\begin{proof}
Apply \Cref{th:main,cor:types}. Every type has approval utilities, and the additament core$^+$ is the core$^+$.
\end{proof}

This strengthens the lottery of \citet{ALSVW24} with Strong UFS ex ante and FJR ex post for binary utilities. In committee elections, expenditure equals the number of winners, so GRP is also a guarantee about representation. It implies \emph{group fair share} (GFS), which requires for approval utilities that $\sum_{a\in A(S)}x_a\ge\sum_{i\in S}(b_i/B)\beta_i(B)$ for every nonempty $S\subseteq N$. In committee elections, this condition becomes
\begin{equation}\label{eq:gfs}
       \sum_{a\in A(S)} x_a\ \ge\ \sum_{i\in S}\frac{b_i}{k}\min\{k,|A_i|\}.
\end{equation}
For equal entitlements, the following guarantee is due to \citet{AV26}, who also compute the lottery in polynomial time.

\begin{corollary}\label{cor:approval-committees}
Every approval committee election admits a lottery over size-$k$ committees that satisfies GRP, Strong UFS and GFS ex ante and the core$^+$ ex post.
\end{corollary}
\begin{proof}
By \Cref{th:approval-core}, it remains to derive GFS from GRP. For every $T\subseteq S$, bounding $\min\{k,|A_i|\}$ by $k$ for $i\in S\setminus T$ and by $|A(T)|$ for $i\in T$ gives
\[
 \sum_{i\in S}\frac{b_i}{k}\min\{k,|A_i|\}
 \le b(S\setminus T)+\frac{b(T)}{k}|A(T)|
 \le b(S\setminus T)+|A(T)|.
\]
Minimizing over $T$ shows that the right side of \eqref{eq:gfs} is at most $R_b(S)$, and \eqref{eq:grp} completes the proof.
\end{proof}

We cannot add GFS for arbitrary costs, since \citet{ALSVW24} show that it is incompatible even with JR for approval PB.

\subsection{Fractional EJR and FJR}
Let $I(S)=\bigcap_{i\in S}A_i$. For approval utilities, \emph{fractional EJR}~\citep{PPSSW25} requires that some member of each group receive in expectation at least the number of common approvals the group can buy fractionally. That is,
\[
 \max_{i\in S} u_i(x)\ \ge\ t(S):=
 \max\left\{\sum_{a\in I(S)}z_a : z\in[0,1]^C,\ c(z)\le b(S)\right\}
 \qquad(\varnothing\ne S\subseteq N).
\]
In committee elections, $t(S)=\min\{b(S),|I(S)|\}$, and the property is known as cake EJR. \citet{ALSVWCollective} combine cake EJR and GRP ex ante with EJR ex post for approval committees. We strengthen EJR to FJR and allow arbitrary costs.

\begin{theorem}\label{th:approval-fjr}
Every approval PB instance admits a lottery that satisfies GRP and fractional EJR ex ante, and FJR and BB1 ex post.
\end{theorem}
\begin{proof}
Modify the greedy rule in the proof of \Cref{th:fjr} by allowing each nonempty group $S$ of active voters two kinds of requests.
\begin{itemize}
\item A fractional request buys projects in $I(S)$ in increasing order of cost until the budget $b(S)$ or the set $I(S)$ is exhausted, so at most one project is bought fractionally. Its level is $t(S)$.
\item An integral request buys a set $T\subseteq C$ with $c(T)\le b(S)$. Its level is $\min_{i\in S}|T\cap A_i|$.
\end{itemize}
Start with all marginals at zero. At each step, choose a request of the highest level, breaking ties among integral requests by minimum cost, and take the coordinatewise maximum of the current marginals and the chosen request. Retire the requesting group, and repeat until no request of positive level remains.

Each requesting group can fund its request with each member paying only for projects she approves. For a fractional request all members approve every purchase. For an integral request the funding argument in the proof of \Cref{th:fjr} applies, because the chosen request has the highest level among integral requests and the minimum cost at that level. Charge only for increases in the marginals. Since the paying groups are disjoint, \Cref{lem:flow,lem:round} give GRP and the budget guarantees.

A voter retiring at level $t$ receives at least $t$ approvals in expectation and at least $\lfloor t\rfloor$ in every realization, since projects bought in full appear in every realization. As in the proof of \Cref{th:fjr}, for any request of positive level $t'$, the first member of its group to retire does so at level $t\ge t'$. Applied to fractional requests, this gives fractional EJR ex ante. Applied to integral requests, whose levels are integers, it gives FJR ex post.
\end{proof}

\section{Full Strong UFS under an Expected Budget}\label{sec:mean}
In \Cref{th:main} every realization contains the same stable set. By allowing the stable set to vary, we obtain full Strong UFS for all additive utilities when only the expected cost is constrained.

\begin{theorem}\label{th:mean}
Every additive PB instance admits a lottery with expected cost $B$ that satisfies GRP and Strong UFS ex ante and the additament core$^+$ ex post.
\end{theorem}

The theorem does not bound the costs of individual realizations.

\begin{proof}
We use the existence of a stable set whose cost is at most the budget, which follows from \Cref{lem:fund} and the stability argument in the proof of \Cref{th:main}. If the total cost of all projects is less than the budget, the set of all projects qualifies. The result allows arbitrary positive costs, including projects that cost more than the budget.

\hdr{Separating payments and utilities.}
Ignore for now the projects that no voter values. For every stable set $W$, allow any division of the cost of each project in $W$ among the types that value it. Write $f_i$ for the total assigned to type $i$. The payments $f_i$ need only respect the budgets in expectation. We first find a lottery over such pairs $(W,f)$ with $\E f_i\le b_i$ and $\E u_i(W)\ge\beta_i$ for all $i$. By convex separation it suffices, for arbitrary $q_i>0$ and $\lambda_i\ge0$, to find one pair with
\begin{equation}\label{eq:goal}
 \sum_i q_i f_i-\sum_i\lambda_i u_i(W)\le
 \sum_i q_i b_i-\sum_i\lambda_i\beta_i .
\end{equation}
Indeed, the convex hull of the vectors $(f_i,u_i(W))_i$ over all such pairs is compact. A strict separator with some $q_i=0$ remains strict after a small positive perturbation of these weights.

\hdr{Discounting projects.}
Let $q_a^*=\min_{i:u_{ia}>0}q_i$ and $r_i=\lambda_i/q_i$. Choose discounts $0\le d_{ia}\le r_i u_{ia}$ with $\sum_i d_{ia}=\min\{c_a,\sum_i r_i u_{ia}\}$. Write
\[
 e_{ia}=r_i u_{ia}-d_{ia},\qquad
 \bar c_a=c_a-\sum_i d_{ia},\qquad
 \bar b_i=b_i-r_i\beta_i+\sum_a e_{ia}.
\]
For a vector $x^i\in[0,1]^C$ with $c(x^i)\le b_i$ and $u_i(x^i)=\beta_i$, we have $\bar c(x^i)\le c(x^i)-\sum_a d_{ia}x^i_a\le\bar b_i$, so these budgets are nonnegative. Let $F$ be the set of projects $a$ with $\bar c_a=0$. On the remaining projects, apply the stable-set existence result with costs $q_a^*\bar c_a$ and budgets $q_i\bar b_i$ to obtain a set $P$. For this selection, omit types with zero budget and types that value none of the remaining projects. This does not affect stability: the latter types never participate in a block, and deleting participants with zero budget from a block leaves a block, because the proposal has positive cost. If no type remains, let $P=\varnothing$. Let $W=F\cup P$.

\hdr{The objective.}
Charge each selected project in full to a type that values it and has the minimum $q_i$. If $\bar c_a>0$, then $e_{ia}=0$ for all $i$, so every project with a positive excess $e_{ia}$ is in $F$. Consequently
\begin{align*}
 \sum_{a\in W}\left(q_a^*c_a-\sum_i\lambda_i u_{ia}\right)
 &\le\sum_{a\in P}q_a^*\bar c_a-\sum_{i,a}q_i e_{ia}\\
 &\le\sum_i q_i\bar b_i-\sum_{i,a}q_i e_{ia}
 =\sum_i(q_i b_i-\lambda_i\beta_i).
\end{align*}
The first inequality uses $q_a^*\le q_i$ whenever $d_{ia}>0$. This is \eqref{eq:goal}.

\hdr{Stability.}
The residual set $P$ is also stable at unscaled costs $\bar c$ and budgets $\bar b$. Indeed a block there would yield a block in the scaled instance by taking $y'_i=y_i/q_i$ and $z'_a=z_a/q_a^*$, preserving costs and budgets and giving each participant at least $D_i^P/q_i$. Here $P$ is evaluated in the instance restricted to $C\setminus F$. Removing the projects in $F$ from a proposal lowers the evaluation of $i$ by at most $y_i u_i(F)$, so $W$ is stable in the instance on $C$ with costs $\bar c$ and budgets $\bar b$.

If $h_i(W)>0$ then $u_i(W)+h_i(W)>\beta_i$, since otherwise $x^i$ would block alone at residual cost at most $\bar b_i$. Suppose that $(y,z)$ blocks $W$ in the original instance. Each participant has $h_i(W)>0$. Since $e_{ia}>0$ only for $a\in W$,
\[
 \sum_a d_{ia} z_a\ \ge\ r_i D_i^W-y_i\sum_a e_{ia}
 \ \ge\ y_i(b_i-\bar b_i).
\]
Subtracting all discounts from the original cost gives $\bar c(z)\le\sum_i\bar b_i y_i$, which contradicts the stability of $W$ in the discounted instance.

\hdr{Completion.}
The expected payments of the resulting lottery respect all budgets, and project $a$ receives $c_a\Pr(a\in W)\le c_a$. Split the payments of each type among its members, restore the projects that no voter values, and apply \Cref{lem:flow}. If the initial marginal is $x_a<1$ and the resulting one is $x'_a$, add $a$ whenever absent with conditional probability $(x'_a-x_a)/(1-x_a)$. The new marginals satisfy GRP and spend exactly $B$. Every realization is a superset of its original stable set, so stability and the expected utility bounds persist.
\end{proof}

\subsection{An Obstacle to BB1}
The lottery of \Cref{th:main} contains a fixed stable set in every realization. The next example shows that no lottery of this form can achieve full Strong UFS with the prescribed expected cost, even though the election admits a lottery with all the desired properties.

\begin{example}[A common stable subset can prevent Strong UFS]\label{ex:fixed}
Take four unit-cost projects and three seats. There are three pairs of identical voters and one additional voter. The table gives the utilities of a voter of each type and the total budget of each type, where each voter has entitlement $3/7$.
\[
\begin{array}{c|cccc|c}
 \text{type}&a&b&c&d&\text{budget}\\ \hline
 A&1&1/4&0&0&6/7\\
 B&0&1&1/4&0&6/7\\
 C&1/4&0&1&0&6/7\\
 D&0&0&0&1&3/7
\end{array}
\]
The Strong UFS benchmark of each type equals its budget.

\hdr{Every stable set contains at least two of $a,b,c$.}
For a set containing only $a$ among these, propose one unit of $b$, with both voters of type $B$ participating at level one and both voters of type $A$ at level $1/5$. The required utilities are $1$ and $(1+1/4)/5=1/4$, both reached with strict improvement. The available budget is $(6/7)(1+1/5)=36/35>1$. The cases of only $b$ and only $c$ are symmetric. If none of the three is selected, the same proposal still blocks. Whether $d$ is selected is immaterial.

\hdr{No stable set can be fixed in every realization.}
By symmetry, suppose that every realization contains $a$ and $b$. For Strong UFS, type $C$ needs $x_c\ge 6/7-1/4=17/28$ and type $D$ needs $x_d\ge3/7$. Consequently
\[
 \E|W|\ge 2+17/28+3/7=3+1/28.
\]
This exceeds the budget even if the sizes of the realizations may vary.

\hdr{A lottery with all the desired properties.}
Select all projects but one, omitting $d$ with probability $4/7$ and each of $a,b,c$ with probability $1/7$. Each type can spend its full budget on its favorite project, so the marginals satisfy GRP and Strong UFS. Every triple is stable. For each type $i$ the threshold $u_i(W)+h_i(W)$ equals its total value $u_i(C)$. Give type $i$ the personal price $b_i u_{ig}/u_i(C)$ for project $g$. The personal prices of $a,b,c,d$ then sum to $6/7,6/7,6/7,3/7$, respectively. In a block, each participating type $i$ would pay at least $b_iy_i$, but every nonzero proposal costs strictly more than the sum of its personal prices, a contradiction.
\end{example}

\Needspace{7\baselineskip}
\section{Efficiency before and after Randomization}\label{sec:eff}
\begin{theorem}\label{th:efficient}
Every additive PB instance admits a lottery that satisfies the fractional core, GRP and fractional PO ex ante, and fractional PO and BB1 ex post.
\end{theorem}

By \Cref{sec:model}, the lottery also satisfies Strong UFS, and its ex-post fractional PO follows from ex-ante fractional PO. The main step is therefore to find a fractional outcome with the three ex-ante properties. The difficulty is that a capped Lindahl equilibrium may leave money unspent even though some projects are still available. Extending its payments to a maximum flow can restore GRP, but arbitrary increases could compromise efficiency. We adjust the weights of a supporting welfare objective as the flow grows.

\begin{lemma}\label{lem:fractional}
Every additive PB instance admits a vector $x\in[0,1]^C$ with $c(x)=B$ that satisfies the fractional core, GRP and fractional PO.
\end{lemma}
\begin{proof}
Start from a zero-respecting capped Lindahl equilibrium $(z,p)$, whose existence follows from the work of \citet{KP25} by using expenditure variables $c_az_a$, caps $c_a$, and utilities $u_{ia}/c_a$. We may rescale each nonzero row so all its positive entries exceed one, as their existence theorem requires. This preserves individual demand. The relevant properties are that $z$ maximizes each voter's utility in the box at personal budget $b_i$, that $p_i(z)\le b_i$, that $\sum_i p_{ia}\le c_a$ with equality when $z_a>0$, and that $p_{ia}=0$ whenever $u_{ia}=0$ and $z_a>0$.

Their theorem excludes some degenerate cases, which we handle as follows. Remove zero-utility voters for this initial equilibrium and restore them later with zero prices. If necessary, append an auxiliary project whose cost is the total entitlement of the remaining voters and whose utility is $\varepsilon>0$ for each of them, so that the caps suffice to absorb the budget. Omit projects that no voter values. Obtain an equilibrium, discard the auxiliary coordinate, and let $\varepsilon\downarrow0$ along a convergent subsequence of the original coordinates and prices, which lie in compact boxes. Individual optimality passes to the limit. For an alternative $y$ affordable at the limit prices, use $\theta_\varepsilon y$ at the approximating prices, where $\theta_\varepsilon=b_i/\max\{b_i,p_i^\varepsilon(y)\}\to1$, and assign zero to the auxiliary coordinate. The auxiliary project contributes at most $\varepsilon$ to the utility of the equilibrium allocation. Column equalities on positive limit coordinates and zero-respecting prices also pass to the limit. Restore the omitted projects with coordinate and price zero. If every utility is zero, any $x$ with $c(x)=B$ satisfies the lemma.

The payments $f_{ia}=p_{ia}z_a$ form a feasible flow in the network of \Cref{lem:flow} with project totals $c_az_a$. The fractional knapsack optimality conditions for each nonsatiated voter give a positive $\lambda_i$ such that
\[
 p_{ia}\le\lambda_i u_{ia}\ (z_a=1),\qquad
 p_{ia}=\lambda_i u_{ia}\ (0<z_a<1),\qquad
 p_{ia}\ge\lambda_i u_{ia}\ (z_a=0).
\]
For a satiated voter, every positively valued project is already fully selected, so choose $\lambda_i>0$ large enough for the first inequality. The others follow from zero-respecting prices. Zero rows can use any positive weight. Thus the scores $s_a=\sum_i\lambda_i u_{ia}$ satisfy $s_a\ge c_a$ at $z_a=1$, $s_a=c_a$ at fractional $z_a$, and $s_a\le c_a$ at $z_a=0$.

Let $T=\{a:z_a>0\}$. Maximize the flow on $T$ while retaining the existing project totals as lower bounds. Augmenting paths show this is possible without decreasing any project total. Among these maximum flows, choose one in which every voter $i$ who spends less than $b_i$ in some allowed maximum flow also spends less than $b_i$. Such a flow can be obtained by averaging, over the voters for whom it is possible, one allowed maximum flow that leaves that voter's budget slack. If there is no such voter, any allowed maximum flow works.

Let $V$ be the voters with unspent money. We claim that if the flow is not globally maximum, some $i\in V$ values a project outside $T$. Indeed, take a simple augmenting path in the full network. Its terminal project lies outside $T$, because the flow is maximum on $T$. An outside project cannot be an intermediate vertex, since it has no positive flow to reverse. Let $j$ be the voter just before the terminal project. If the path is not already a direct path from an unspent voter, augment only its prefix ending at $j$, and reduce $j$'s source flow by the same sufficiently small amount. The reverse edge entering $j$ guarantees enough old expenditure for this reduction. This rerouting preserves total flow and every project total and makes $j$'s budget slack in another allowed maximum flow. Our choice of flow implies $j\in V$, proving the claim.

If no voter in $V$ values a project outside $T$, stop. Otherwise increase $\lambda_i$ by the same amount for every $i\in V$, namely
\[
 \alpha=\min_{\substack{a\notin T:\sum_{i\in V}u_{ia}>0}}
          \frac{c_a-s_a}{\sum_{i\in V}u_{ia}}\ge0.
\]
Add all newly tight projects to $T$ and again maximize flow, preserving its old project totals, choosing the maximum flow as before. A project in $T$ valued by a voter in $V$ must already be fully funded, since otherwise there is a direct augmentation inside $T$. Thus among projects already in $T$, only fully funded ones can gain score. The following invariant is preserved throughout. Projects with positive flow have score at least cost, those of score strictly above cost are full, and projects outside $T$ have score at most cost. At least one project enters $T$ each time, including when $\alpha=0$, so after at most $|C|$ iterations the flow is globally maximum.

Divide its project totals by costs. If the cost is below $B$, fill remaining coordinates in decreasing order of $s_a/c_a$ until the cost is $B$. All projects with score-to-cost ratio above one were already full, and any positive but nonfull coordinate had ratio one. Hence the resulting $x$ is a fractional knapsack maximizer of the final positive weighted welfare. This proves fractional Pareto optimality. The maximum-flow argument in \Cref{lem:flow} proves GRP. Project totals never decreased, so $x\ge z$. Hence every $w\in[0,1]^C$ with $p_i(w)\le b_i$ satisfies $u_i(w)\le u_i(z)\le u_i(x)$. If a group $S$ blocked with some $w$, then $p_i(w)>b_i$ for every $i\in S$, and summing would give $c(w)\ge\sum_{i\in S}p_i(w)>b(S)$, a contradiction. This proves the fractional core.
\end{proof}

\begin{proof}[Proof of \Cref{th:efficient}]
Apply \Cref{lem:round} to the marginals of \Cref{lem:fractional}. The marginals are unchanged, so all three ex-ante properties hold. Ex-ante fractional PO implies ex-post fractional PO, as shown in \Cref{sec:model}.
\end{proof}

\section{Open Questions}\label{sec:open}
\Cref{th:main,th:mean} each achieve all but one part of the following target.

\begin{open}\label{open:main}
Does every additive PB instance admit a lottery with expected cost $B$ that satisfies Strong UFS ex ante, and the additament core$^+$ and BB1 ex post?
\end{open}

The question is open even without GRP and even for committee elections. \Cref{ex:fixed} shows that a positive answer cannot rely on a stable set that is contained in every realization. By \Cref{th:approval-core}, the answer is positive for approval utilities.

Our results establish the existence of the lotteries. For approval committees with equal entitlements, \citet{AV26} compute a lottery satisfying GRP and the core$^+$ in polynomial time.

\begin{open}\label{open:computation}
Can a lottery satisfying GRP ex ante, and the additament core$^+$ and BB1 ex post, be computed in polynomial time for every additive PB instance? Is this possible for approval utilities with arbitrary costs?
\end{open}

\FloatBarrier
{\small
\bibliography{fair-lotteries-core}}

\appendix

\section{Proof of the Funding Lemma}\label{app:fund}
We prove \Cref{lem:fund} using the ordered harmonic entropy of \citet{CRSS26}. Our starting points are their removal argument and their estimate for voters who spend less than half their budget. What we add is a bound on the payment of each type for each project, including a bound from the cost of replacing that project. As in \Cref{sec:model}, we treat each type as a single voter and refer to its utilities and payments as its row. The column of a project consists of the payments or offers that it receives, and a column is slack if these sum to less than the cost of the project.

\hdr{Selection.}
Fix a value $\varphi>0$ below every positive utility, called the phantom, and write $a_i=\max\{h_i(P),\varphi\}$. For amounts $p_{ij}$ on $j\in P$, let $s_i(x)$ solve
\begin{equation}\label{eq:clip}
 x s_i(x)+\sum_{j\in P}\min\{p_{ij},u_{ij}s_i(x)\}=b_i,\qquad x>0 .
\end{equation}
Set $\sigma_i=s_i(a_i)$. Replace each amount by $\min\{p_{ij},\sigma_i u_{ij}\}$, retaining the notation $p_{ij}$, and denote the sum of the clipped amounts by $t_i=b_i-a_i\sigma_i$. For each type let $w_1\ge w_2\ge\cdots$ be the positive values outside $P$ and the phantom, with prefix sums $S_j$. Maximize
\[
 \sum_i F_i-c(P),\qquad F_i=-\sum_j w_j s_i(S_j),
\]
over clipped systems with $\sum_i p_{ij}\le c_j$ for $j\in P$ and $\sum_i\sigma_i u_{ig}\le c_g$ for $g\notin P$, breaking ties toward higher cost. The list and its prefix sums depend on the type. For a zero row the score is constant. The feasible set is nonempty by taking all projects, and compactness gives a maximum. The calculations of \citet{CRSS26} for a single row apply after dividing a row's money by $b_i$ and multiplying its resulting monetary quantities and score by $b_i$. Every comparison then sums in actual money. In particular,
\begin{align}
 \sum_i\sigma_i u_{ig}&<c_g &&(g\notin P),\label{eq:strict}\\
 p_{id}&=\sigma_i u_{id} &&\left(d\in P,\ \sum_i p_{id}<c_d\right).\label{eq:slack}
\end{align}
The first inequality follows from the tie-break by inserting a tight project. For the second, an increase of a submaximal payment on a slack column followed by clipping strictly lowers the first ratio, weakly lowers all later ratios, and preserves eligibility.

\hdr{Replacement costs.}
For $d\in P$ with $v=u_{id}>0$, let $R_{id}$ be the least cost of a project $g\notin P$ with $u_{ig}=v$, and set $R_{id}=+\infty$ if there is no such project. Define the ceilings
\begin{equation}\label{eq:caps}
 l_{id}=\begin{cases}
 0 & u_{id}=0,\\
 p_{id} & \sum_j p_{jd}=c_d,\\
 \min\{c_d,\ R_{id},\ p_{id}+\min\{p_{id},b_i-t_i\}\} & \text{otherwise}.
 \end{cases}
\end{equation}
By \eqref{eq:strict} and \eqref{eq:slack}, $R_{id}>p_{id}$ whenever $u_{id}>0$ and $\sum_jp_{jd}<c_d$. In particular, $p_{id}\le l_{id}\le 2p_{id}$.

\begin{lemma}[Individual payment bounds]\label{le:fund}
There are payments $f_{id}$ for $d\in P$ with
\[
 p_{id}\le f_{id}\le l_{id},\qquad \sum_d f_{id}\le b_i,\qquad \sum_i f_{id}=c_d\quad(d\in P).
\]
\end{lemma}
\begin{proof}
Starting at $p$, simultaneously raise each entry at speed $u_{id}$ until its row spends $b_i$, its column fills, or the entry reaches $l_{id}$. Freeze entries as they stop. If a column $d$ remains slack at termination, write $m_i$ for its final amount in row $i$. Thus $\sum_i m_i<c_d$. We show that the total loss from deleting $d$, including the cost of replacements, is at most $\sum_i m_i$.

We recall the comparison of \citet{CRSS26} for a gradual removal. In each row we may choose auxiliary amounts on $P$ totaling $b_i$, with $d$ at a highest density (amount divided by value) and with the same clipping as $p$ at $a_i$. The amounts on $P\setminus\{d\}$ must fit their columns. Auxiliary amounts on the disappearing project enter only the row calculation. For $v=u_{id}>0$ let
\[
 (x+v)\psi(x)+\sum_{j\in P\setminus\{d\}}\min\{\widehat p_{ij},u_{ij}\psi(x)\}=b_i.
\]
Then $v\psi(0)=\widehat p_{id}$. At removed utility $\zeta\in[0,v]$ the ordered list includes $\zeta$ when positive, and the rate at prefix $s$ is $\psi(s-\zeta)$. A newly selected project is given its current offer as amount and enters the sum defining $\psi$. Rows with $v=0$ need no extra amount and use ordinary clipping.

Three facts will be used. Without additions the loss is at most $v\psi(0)$, and even after additions the final offer for $d$ is at most that amount. An insertion at the current offers weakly lowers other offers at that instant. Its score gain, measured at the \emph{end} of the deletion with all earlier insertions retained, is at least the amount offered at insertion. The last fact is the persistence comparison of \citet{CRSS26}. It applies row by row, including to an insertion made at time zero. Column equality is needed only to pay for an insertion in the aggregate.

Classify the positive entries of $d$ as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $m_i<l_{id}$, the row exhausted its entitlement. Use the terminal raised amounts. At $d$ the density started at $\sigma_i$ and grew at unit speed until the row stopped. Other densities started no higher and grew no faster. Clipping therefore recovers the original payments and the preceding comparison bounds both loss and final offer by $m_i$.
\item If $m_i=l_{id}$, the term $c_d$ cannot be binding since the column is slack. Use the original payments off $d$ and amount $p_{id}+b_i-t_i$ on $d$. This preserves the initial clipped row and puts $d$ at a highest density. If $m_i=p_{id}+b_i-t_i$, both bounds follow directly.
\item In the remaining cases use the same auxiliary amounts as in (ii). If $m_i=2p_{id}<p_{id}+b_i-t_i$, then $v<a_i$ by \eqref{eq:slack}. For clarity, we verify the improved estimate of \citet{CRSS26} in this case. Write $a=a_i$ and $\sigma=\sigma_i$. We have $\psi(a)=\sigma$ and $a\psi(a-v)\le(a+v)\sigma$ by monotonicity of $(x+v)\psi(x)$. In the no-addition loss, the first entry contributes $a(\psi(a-v)-\psi(a))$. For the subsequent entries $w_j\ge v$, convexity gives
\[
 w_j[\psi(S_j-v)-\psi(S_j)]\le v[\psi(S_{j-1})-\psi(S_j)].
\]
Including the inserted entry $v$ at the end of this prefix, the remaining terms telescope to at most $v\psi(a)$. Thus the loss is at most $2v\sigma$. If a favorite of value $a$ remains outside, the final offer is at most $v\psi(a-v)\le2v\sigma$. If one is inserted, the rate at zero just after the first such insertion equals the preceding rate at $a$, at most $\sigma$, by the clipping equation. Later insertions can only lower it.
\item Otherwise $m_i=R_{id}$. Designate a project $g_i\notin P$ with $u_{ig_i}=v$ and $c_{g_i}=R_{id}$ as the replacement for this row. We charge $c_{g_i}$ to the row and show below that the row suffers no other loss.
\end{enumerate}

\hdr{Coordinating the replacements.}
At time zero, insert the set $G$ of all designated replacements, giving every row its \emph{original} offer $\sigma_i u_{ig}$ for every $g\in G$. All columns fit by \eqref{eq:strict}. In any order, successive current offers are at most these amounts. Clipping larger amounts weakly lowers rates and only increases the ordered score. More precisely, in the comparison at the end of the removal one can replace a current offer by the original larger amount by monotonicity of the clipping equation on the same final list. Thus the time-zero insertions have nonnegative final gain for every row. The order may be chosen independently in the analysis of each row, since the amounts are fixed.

For a row in (iv), first consider inserting only its own replacement $g_i$ and deleting $d$. The replacement has the same value $v$ as $d$ and, by \eqref{eq:slack}, the same amount $\sigma_iv=p_{id}$. The ordered outside list and the rate at every prefix are therefore unchanged, and so is the score. The other time-zero insertions only improve the comparison. When $v\ge a_i$, we also have $v\psi_{\rm new}(0)\le v\sigma_i$ after inserting the replacement, because substituting $\sigma_i$ at zero accounts for $p_{id}$ through $v\sigma_i$ and contributes an additional $v\sigma_i$ from the replacement. If $v<a_i$, a favorite of value $a_i$ remains unless one is subsequently inserted. With a favorite remaining, substituting $\sigma_i$ at $a_i-v$ gives equality before the other additions, and hence the final offer is at most $v\sigma_i$. If a favorite is inserted, use the first-favorite argument of (iii). In all cases the final offer for $d$ is at most $p_{id}\le m_i$.

\hdr{Finishing the exchange.}
Remove $d$ continuously, using $\zeta_i=\theta u_{id}$ for $0\le\theta\le1$. Whenever any other outside column reaches its cost, insert it at the current offers. Continuity between insertions and the drop in other offers ensure that the process finishes with weak inequalities. The final column for $d$ is strictly slack by $\sum_i m_i<c_d$. Surviving original amounts fit because they are at most the terminal raised amounts. Clip at the final reserve sizes. Every insertion after the initial batch pays for itself by persistence. The initial batch costs at most the sum of $m_i$ over the rows in (iv), since a replacement shared by several rows is paid for only once. Thus the net score increases by at least $c_d-\sum_i m_i>0$, a contradiction.
\end{proof}

\begin{proof}[Conclusion of the proof of \Cref{lem:fund}]
Equations \eqref{eq:clip}--\eqref{eq:slack} and \Cref{le:fund} give \eqref{eq:offer}--\eqref{eq:twice}. It remains to check the sharper bound for a type with approval utilities. If every project it approves is in $P$, then $C_i(V_i)=c(A_i)$ and the bound follows since $l_{id}\le c_d$. Otherwise, let $\lambda$ be the cost of the cheapest approved project outside $P$. On a full column $l_{id}=p_{id}\le \sigma_i u_{id}\le\lambda u_{id}$. On a slack approved column, this project is a replacement, so $l_{id}\le R_{id}=\lambda$. Thus
\[
 \sum_{d\in P}l_{id}\le\sum_{d\in P}\min\{c_d,\lambda u_{id}\}
 =\lambda V_i-\sum_{a\in C}(\lambda u_{ia}-c_a)_+\le C_i(V_i).
\]
The last inequality follows as in \eqref{eq:costbound}.
\end{proof}

\section{Integral Pareto Optimality}\label{app:pareto}
A set $W$ is \emph{Pareto optimal among integral sets} at its cost if no set of cost at most $c(W)$ gives every voter weakly higher utility and some voter strictly higher utility. We can impose this property ex post while retaining the expected utility guarantees of \Cref{th:main,cor:types}. The argument does not guarantee BB1, GRP or the additament core$^+$.

\begin{proposition}\label{prop:pareto}
Consider any lottery with expected cost $B$ in which every realization costs less than $B+\max_a c_a$. There is another lottery with these two properties, coupled with the first, such that every voter weakly improves in every coupled realization and every realization is Pareto optimal among integral sets at its cost.
\end{proposition}
\begin{proof}
For each realization $W$, let $V^-$ maximize the sum of utilities over the sets of cost at most $c(W)$ that every voter weakly prefers to $W$. Then $V^-$ is Pareto optimal among integral sets at its cost, and $\E c(V^-)\le B$. Starting at $V^-$, while the cost is below $B$, add an unselected project. If the enlarged set is not Pareto optimal among integral sets at its cost, replace it by a set that is, as before. Each iteration lexicographically increases the pair consisting of the total utility and the cardinality, so the process ends with a set $V^+$ of cost at least $B$. Each iteration starts from a set of cost less than $B$, so $c(V^+)<B+\max_a c_a$ if there is at least one iteration, and $V^+=V^-$ otherwise. Since $\E c(V^-)\le B\le\E c(V^+)$, a mixture of the two lotteries has expected cost $B$.
\end{proof}

Apply the proposition to the lottery of \Cref{th:main}. In committee elections, every new realization has cost less than $k+1$ and the expected cost is $k$, so every realization has exactly $k$ winners. The new lottery also satisfies the \emph{core up to one} of \citet{Skowron26}, in the following sense: for no realization $W$ are there a nonempty $S\subseteq N$ and $T\subseteq C$ with $c(T)\le b(S)$ such that every $i\in S$ has $u_i(T)>u_i(W)$ and $u_i(T)\ge u_i(W)+\max_a u_{ia}$. Indeed, let $W'$ be the realization of the original lottery coupled with $W$. By the proof of \Cref{th:main}, every $T$ with $\pi_i(T)\le b_i$ satisfies $u_i(T)<u_i(W')+h_i(W')\le u_i(W)+\max_au_{ia}$ if $h_i(W')>0$, and $u_i(T)\le u_i(W')\le u_i(W)$ otherwise. Since $\sum_i\pi_{ia}\le c_a$, some member of $S$ satisfies $\pi_i(T)\le b_i$.
\end{document}